\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{rgb}{0.07,0.23,0.34}
\definecolor{link}{rgb}{0.00,0.33,0.35}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdfauthor={Su XU},pdftitle={The extremal density of minimal percolating sets on the square grid}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\newcommand{\NN}{\mathbb N}

\newcommand{\cl}[1]{\langle #1\rangle}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\reflean}[1]{\par\smallskip{\raggedright\noindent\small\color{link}\textit{Lean.}\enspace #1\par}\smallskip}
\newcommand{\wt}{\tfrac{15}{2}}
\newcommand{\half}{\tfrac12}

\allowdisplaybreaks[2]

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The extremal density of minimal\\[4pt]
percolating sets on the square grid\par}
\vspace{8pt}
{\large Su XU}\\[3pt]
{\small\href{https://orcid.org/0009-0008-9400-1624}{ORCID 0009-0008-9400-1624}
\quad$\cdot$\quad January 2027}
\\[4pt]
{\footnotesize Human direction by Su XU. AI-generated proofs and text.
See Section~\ref{formal}.}
\end{center}
\begin{abstract}
In two-neighbour bootstrap percolation, a minimal percolating set fills the
grid and loses this property upon deletion of any one of its sites. We prove
that every such set on an $m$ by $n$ grid, with $m,n\ge2$, has size at most
$2((m+3)(n+3)-5)/15$. This matches the asymptotic lower bound of
Fern\'andez Burl\'o and gives the exact limiting density $2/15$ on squares.
The main step is to charge a rectangle for the parts of its sides accessible
to other internally spanned rectangles. These charges control overlaps
in a decomposition into two or three pieces. A balanced joining construction
gives a lower bound with error $O(n\log n)$ at every square size.
The accompanying Lean~4 proof establishes both finite bounds and the
limit directly from the infection rule.
\end{abstract}
\noindent{\small\textit{Keywords.} Bootstrap percolation, extremal combinatorics,
minimal contagious sets, formal proof.}
\section{The problem and the result}
Write $[n]=\{1,\ldots,n\}$. A site of $[m]\times[n]$ has as neighbours
the sites at Manhattan distance one in the grid. Starting with a set of
infected sites, infect every site with at least two infected neighbours.
Infections are permanent. The final infected set is the \emph{closure}.
A set percolates if its closure is the whole grid. It is \emph{minimal}
if no proper subset percolates. By monotonicity it suffices to test single
deletions. Let $E(m,n)$ be the maximum cardinality of a minimal
percolating set and write $E(n)=E(n,n)$.

Morris proved existence of the limiting density, bounded it between
$4/33$ and $1/6$, and conjectured the lower endpoint
\cite[Theorems 1 and 2, Conjecture 1]{M}. Fern\'andez Burl\'o
\cite[Theorems 1 and 2]{FB} disproved that conjecture with a seven-column
construction giving $2/15$, and obtained the upper bound
$60(m+4)(n+4)/361$. We answer the last question in~\cite{FB}.

\begin{thm}\label{main}
For $m,n\ge2$,
\begin{equation}\label{up}
  15E(m,n)+10\le 2(m+3)(n+3).
\end{equation}
For every positive integer $n$, with $d=\lfloor\log_2 n\rfloor$,
\begin{equation}\label{low}
 2n^2\le 15E(n)+(4d+21)n.
\end{equation}
Consequently $\displaystyle\lim_{n\to\infty} E(n)/n^2=2/15$.
\end{thm}

The obstruction to a direct area induction is that disjoint sets of seeds can
fill overlapping rectangles. The overlap also gives information. A piece
that can be filled independently may make seeds in the other piece
dispensable. We quantify this effect on the four sides of a rectangle.
The proof below includes a finite collection of arithmetic implications
proved in Lean. We specify their hypotheses and conclusions so they can
also be checked separately. The formalization uses neither the previous
upper bound nor a convergence hypothesis.
\reflean{In namespace \code{Morris}, see \code{rectangle\_upper},
\code{finite\_lower}, \code{finite\_upper} and \code{density}.
Section~\ref{formal} describes the proof files and the use of AI.}

\section{A decomposition that remembers the other seeds}\label{setup}
We work in the full lattice. The bounding rectangle of a set is closed,
so computing its closure in any containing rectangle gives the same result.
Two filled rectangles at distance at most two fill their rectangular hull.
Indeed, one first closes a shortest path between them, and a connected
set fills its hull by adding its sites in connected order. Each extension
by one site fills the new row or column along the previous edge. Conversely,
a union of rectangles pairwise at distance at least three is closed, since a
site outside a rectangle has at most one neighbour in it. Repeated merging,
starting at singleton seeds, therefore computes the closure.

Fix a minimal percolating set $F$. If $A\subseteq F$ then
\begin{equation}\label{trace}
                 F\cap\cl A=A .
\end{equation}
Otherwise $F$ with one omitted seed could recover it. Call a nonempty
$A\subseteq F$ a \emph{node} if $\cl A$ is a rectangle $R$, and write
$A_R=A$. In particular, two disjoint nodes have no seeds in the intersection
of their rectangles. A proper subnode can be any node on a proper subset,
regardless of the order in which the merges were performed. Every side of
$R$ contains a seed and no two consecutive rows or columns are empty.
These facts follow by bounding the closure and by the stability of an empty
band of width two.

\paragraph{Side charges.}
An external witness for $R$ is a rectangle $\cl B$ for some
$\varnothing\ne B\subseteq F\setminus A_R$. For the top side at height $y$, consider witnesses
whose top is at least $y$ and whose bottom is at most $y+2$. Let $L$ be
the largest length of intersection of their column projections with the
side, or zero if there is no witness. Define the other sides by reflection
and transposition. Length counts lattice sites. For a side of length $d$ set
\[
 G(d,L)=\pos{L-7-\min\{24,(d-L)/2\}},\qquad x_+=\max\{0,x\}.
\]
For an $m$ by $n$ node define
\[
 W(m,n)=(m+3)(n+3),\qquad U(R)=W(m,n)-\sum_{\text{four sides}}G(d,L).
\]
If a child side lies on a parent side and is shorter by $z$, the parent
charge exceeds the child charge by at most $\min\{z,(d-7)_+\}$. The same
witness is available to the child, the overlap drops by at most $z$, and
the uncovered length cannot increase. The loss on a side without such a
child is at most $(d-7)_+$. Conversely a sibling can itself give a new
charge on a child side. In a single comparison we use each child side
at most once.

\begin{prop}\label{ind}
For every node with $i=\min(m,n)\ge2$ and $p=\max(m,n)$,
\begin{equation}\label{budget}
 \wt |A_R|+C(m,n)\le U(R),\qquad
 C(m,n)=\begin{cases}
 5&i=2\text{ or }i\ge7,\\
 \min(8,p+3)&i=3,\\
 8&4\le i\le6.
 \end{cases}
\end{equation}
\end{prop}
We prove this by excluding a counterexample with the fewest seeds in the
fixed set $F$. All proper two-dimensional subnodes satisfy \eqref{budget}
with the same ambient $F$. For children $R_j$ and $z$ additional single
seeds, put $D=U(R)-\sum_j U(R_j)-15z/2$. It suffices that
$D+\sum_j C(R_j)\ge C(R)$. We sometimes retain the actual surplus
$U(R_j)-15|A_{R_j}|/2$ in place of $C(R_j)$. At the root there are no
external witnesses, so the proposition gives \eqref{up}.
\reflean{\code{Span}, \code{Budget}, \code{Transfer}, \code{Reduction}.
The files count all budget terms in twice the displayed units.}

\paragraph{Full-height growth.}
Starting at a full-height subnode one can grow in both horizontal
directions. Nonempty columns beyond it occur at successive gaps one or
two, measured initially from the edge. Each contains exactly one seed
by \eqref{trace}. Two consecutive unit gaps would allow the middle seed
to be dropped. A tail of length $r$ containing $t$ seeds therefore has
$3t\le2r+1$, or $3t\le2r$ if its first gap is two. The same statements
hold vertically.

\begin{lem}\label{selection}
Suppose that a two-dimensional node cannot be \emph{peeled}, meaning that
deletion of no single seed leaves a nonempty node. Choose a proper
subnode $S$ minimizing, in lexicographic order, the pair of width and height deficits
relative to the parent, sorted in nondecreasing order. The remaining
seeds form a node $T$. The two rectangles occupy opposite corners,
can merge and are both two-dimensional. Every proper subnode of $T$
is at distance at least three from $S$. The conclusions hold also if
one restricts the choice to subnodes meeting a specified side.
\end{lem}
\begin{proof}
A proper full-height or full-width subnode would allow peeling the
last seed of a nonempty tail. Hence both deficits are positive for
every proper subnode. There is a candidate even with the restriction,
by taking a singleton on that side. Some component of the closure of
the remaining seeds can merge with $S$, since otherwise the process
would stop. Such a merge strictly enlarges $S$ by \eqref{trace}, preserves
the side condition and improves the sorted pair. It must fill the parent
and use all remaining seeds, again by \eqref{trace}. The same argument
rules out any contact with a proper subnode of $T$. Each axis now has
its two extremes in different children.

To see why a line cannot be a child, consider a vertical line. A singleton
can be peeled. If a seed on the line can reach the other child, remove
an endpoint other than that seed. The remaining line still fills its
own span and can merge. Otherwise the horizontal distance must be two,
as every row of the line is within one step of a seed. The common row
projection then consists of a single empty row between two seeds at
distance two. An endpoint outside this pair could be removed. If the
pair is the entire line, the other child is confined to that single
interior row and can itself lose its far endpoint, or is a singleton.
Interchanging the axes covers a horizontal line.
\end{proof}

We will also use the following variant. If a peelable two-dimensional
node has at least four seeds, a peel can be chosen leaving a two-dimensional
node. For a remaining line with at least three seeds, the point just
removed can merge with a single seed of the line or with the span of
two consecutive seeds. Keep the necessary one or two and remove an
unused endpoint instead. The resulting hull is two-dimensional since
the point is off the line.
\reflean{\code{Tails}, \code{Peel}, \code{Line}, \code{Select},
\code{Split}, \code{Branches}. The restricted choice is used only
at the second split.}

\section{Thin rectangles}\label{thin}
We give the details because the charges on long sides matter even for
a node of bounded height.
\begin{lem}\label{thinlem}
An $m$ by $i$ node with $1\le i\le3$ has $3|A_R|\le2(m+i)$.
Inequality \eqref{budget} holds when the shorter side is two, three or four.
\end{lem}
\begin{proof}
In one row there are at most two seeds in three successive positions.
In two rows there is a pair in different rows at horizontal distance
at most one. To see this, close each row separately. Two resulting
segments must approach within horizontal distance one. For disjoint
projections use the nearest endpoints. At the first column of an
overlap, one row has an endpoint seed and the other has a seed in
that column or an adjacent one. The pair fills a full-height block
of width one or two. For width one the adjacent columns have no
seeds, since one member of the pair would have two seed neighbours.
The two tail estimates give $3|A_R|\le2m+4$ in either case.

A top or bottom witness can cover at most five columns in two rows.
If it covers a starting column, its merger with the starting block
recovers any tail seed in the covered interval. Otherwise, it covers
part of just one tail. If two seeds of that tail were covered, the
prefix to the nearer one could merge with the witness and recover
the farther. Thus there are at most two seeds in the covered interval,
which cannot have six columns. All charges vanish in two rows. This
proves \eqref{budget} there, with surpluses at least $10,7.5,10$ at
lengths $2,3,5$ respectively.

\paragraph{Three rows.}
We prove the count by induction on $m$. Three seeds in two consecutive
columns must span their entire $2$ by $3$ block. Three in one column
or in a $2$ by $2$ square would already give redundancy. In the other
cases merge a middle-row seed with an extreme row and then the other
row, or start from two seeds in the same column on opposite outer rows.
A fourth seed is impossible. This observation and the tails give the
claim for $m=3,4$ by looking at the first and last pairs of columns.
For $m\le2$ transpose.

For $m\ge5$, a full-height node missing the last two columns gives
a right tail of length at least two. If the last gap is two, remove
the last seed. If it is one, the preceding gap is two and one removes
the last two seeds. The width falls by two or three, so induction
applies. By reflection we can assume every full-height node meets
both the first and the last two columns.

If no two seeds in adjacent rows have horizontal distance at most one,
the separately closed rows cannot merge across adjacent rows. Two
outer-row segments must overlap. At the first common column one row
has a seed and the opposite row has a seed there or a pair bracketing
it at distance one. We obtain a full-height start of width one with
two seeds, or width three with three seeds. Adding both tails gives
$3|A_R|\le2m+6$. This possibility matters for the argument in
\cite[proof of Theorem 9(c)]{M}. For example,
\[
        \{(1,1),(2,1),(4,1),(5,1),(3,3)\}
\]
fills a $5$ by $3$ rectangle. Each extreme seed is necessary, and
deleting either inner bottom seed leaves three separated components.
Every full-height subnode needs bottom seeds on both sides of column
three. There is no height-two subnode. The example concerns an
intermediate assertion only and satisfies the stated bound.

Otherwise reflect so that such a pair is in the first two rows and
the first $m-2$ columns. In this region take a widest height-two node
$[a,b]\times[2]$ containing the pair. No top seed lies over it. Its
adjacent columns within the prefix are empty, by maximality and the
full-height restriction. We claim $a=1$. If $a>1$, then $a\ge3$.
The seeds to the left, in columns up to $a-2$, close into components
that cannot meet the node within distance two. Close the node and
the right seeds together. No full-height piece can arise since these
seeds miss the first two columns. The component containing the node
can only extend to the right. Every other component is at horizontal
distance at least three from the left group. This prevents percolation.

If $b\ge m-3$, at most two further seeds lie in the last two columns,
by the local observation and the full-height restriction. Hence
$3|A_R|\le2b+4+6\le2m+6$. Otherwise column $b+1$ is empty and
column $b+2$ has only a top seed. Some component of the remaining
seeds must reach the node within distance two. It starts at $b+2$,
spans the upper two rows and reaches at least column $m-1$, since
the merger is full-height. Every remaining seed is within distance
two of this component, so all belong to it. Applying the two-row
bound twice gives $2b+4+2(m-b-1)+4=2m+6$.

To control charges, intersect the two horizontal witness projections
inside the rectangle, obtaining an interval $J$, empty if either
witness is absent. Take a minimal full-height descendant in a merge
tree. If it misses $J$, at most one tail seed is in $J$ by the prefix
argument. Otherwise no tail seed is in $J$. Its two children each
meet an outer row and each has height at most two. The corresponding
witness on that side captures at most two seeds of a two-row child by
the argument above, or at most one of a one-row child. Thus $J$ has
at most four seeds and length at most nine. If both charges are positive
their sum is at most $m+9-14=m-5$. If only one is positive it is at
most $m-7$. The count now gives \eqref{budget}. At $m=4$ the count
is at most four and the surplus is at least twelve.

\paragraph{Four columns.}
Let the height be $p\ge4$. Take a smallest full-width node, of height
$h$. The two vertical tails contribute at most $2(p-h)+2$ to three
times the count. For $h=1$ the node has at most three seeds. If
peelable with $h>1$, its remainder has width at most three, so the
node contributes at most $2h+9$.

Otherwise use Lemma~\ref{selection} and place the first child at the
lower left. Child widths are two or three. A bottom seed of the second
child must be at distance at least three from the first. Thus the row
projections are disjoint, and if the first width is three there is
an empty row between the children. Widths two and three in that order
would violate the sorted deficit condition since both heights are
at least two. The contribution is at most $2h+8$ for two widths of
two and at most $2(h-1)+12$ otherwise. Here $h\ge4$, and at $h=4$
both children are $2$ by $2$.

Hence $3|A_R|\le2p+12$. For $p\ge7$ neither long side can be fully
covered. Such a witness would be a full-height starting block for the
union. Growth from the witness is on one side only. Its length is at most
five, allowing for one intervening empty column. At length five the
first gap is two. Thus $3|A_R|\le\max(2\cdot4+1,2\cdot5)=10$,
so there are at most three seeds. Height at least seven requires at
least four seeds by the two end rows and the absence of double gaps. Each charge is thus at most
$(p-8.5)_+$. For $p\ge9$ this leaves $U(R)\ge5p+38$, as required.
At $p=7,8$ the counts are at most eight and nine.

For $p=5,6$ one gets $3|A_R|\le2p+11$. Indeed the only unpeelable
core of height at least four with two nonempty tails has $p=6,h=4$,
and there is a stronger bound at $h=4$. At $p=5$ equality would
require a peelable core with two nonempty tails and $h\le3$.
Applying the thin count directly at $h=1,2,3$ gives a strict inequality.
Thus the counts are at most six and seven, respectively.

For $p=4$ suppose there are at least six seeds. The core and tail bounds
exclude $h=1,3,4$. At $h=2$ the core has four seeds and the two tails
one each, since a tail of length two has at most one. Transposition
gives the same statement for the middle two columns. The middle two
rows must have one seed per column. Both end columns are represented,
and a double internal column next to a represented end would cause
redundancy. The first two seeds in column order must be in the same
row, as otherwise they and the fourth can recover the third. Likewise
for the last two. The transposed argument gives a horizontal and a
vertical seed neighbour to a central seed, a contradiction. The bound
of five suffices for \eqref{budget}.
\end{proof}
\reflean{\code{Two}, \code{Capture}, \code{Joint}, \code{Tight},
\code{Prefix}, \code{LocalThree}, \code{PrefixCount}, \code{Three},
\code{FourCore}, \code{SquareFour}, \code{Four}.}

\section{Reduction to two types of overlap}\label{reduction}
In a smallest failure we now have $m,n\ge5$.

\paragraph{Peeling.}
If we can peel a seed, it has distance one or two from the remaining
rectangle. Thus the increments of the two dimensions are $(1,0)$,
$(2,0)$ or $(1,1)$ up to transposition. When adding one row, neither
vertical charge increases. A witness covering the added row and an
old row could merge with the old rectangle and recover the peeled seed.
Otherwise the charge transfers completely or vanishes. The increase in
$U$ is at least $m+3-(m-7)_+\ge8$. When both dimensions grow by one,
the two inherited sides lose at most two in total, so the increase is
at least $\min(m,7)+\min(n,7)+3$. In these cases the child has shorter
side at least four and its required reserve is at least the parent's.
For two new rows the vertical sides lose at most four together, giving
an increase of at least $2(m+1)-(m-7)_+\ge12$. This covers one seed
and a reserve increase of at most three.

\paragraph{First split.}
Apply Lemma~\ref{selection} with no side constraint and reflect to write
\[
 S=[k]\times[l],\quad T=[f+1,m]\times[g+1,n],\quad
 a=m-k,\quad b=n-l.
\]
Intervals with two endpoints include all intervening integers. With
$r=\min(a,b)$ the selection rule implies
\begin{equation}\label{rank}
 r\le\min(f,g),\qquad r=\min(f,g)\ \Longrightarrow\ a+b\le f+g.
\end{equation}

If the projections are disjoint on both axes, both gaps are one,
so the second child has dimensions $a,b$. The gross difference is
$al+kb-9$, with $al+kb\ge2(m+n)-8$ by factoring the terms at their
lower bounds of two. The horizontal sides together lose at most
$\min(m,2(m-7)_+)$, and similarly vertically. Hence
\[
 D\ge J(m)+J(n)-17,\qquad J(d)=2d-\min(d,2(d-7)_+).
\]
Here $J(5)=10$, $J(6)=12$, and $J(d)\ge14$ for $d\ge7$. This suffices.

Otherwise transpose if necessary to have $f<k$. The bottom row of
$T$ is at most $l+2$. A leftmost seed of $T$ must be at distance
at least three from $S$, so $b\ge3$. If $T$ has at most three seeds,
charge them directly. The bottom and left losses are at most $a,b$,
and the other charges at most $(m-7)_+,(n-7)_+$. This gives
\[
 D\ge (a-1)l+(b-1)k+ab+a+b+\min(m,7)+\min(n,7)-22.5 .
\]
The first five terms are at least $2k+4a+3\ge15$, sufficient except
at $5$ by $5$. There $S$ is at most $4$ by $2$, no charge is positive,
and $64-35-22.5$ suffices.

\paragraph{One extra seed.}
If $T$ is peelable, choose a peel leaving a two-dimensional $P$ and
a seed $z$. Suppose first that $P$ has no column in common with $S$.
Then $z$ supplies the left edge of $T$, and $P$ starts at most two
columns to the right of $S$. Since $P$ is a proper subnode of $T$,
it has no common row with $S$ either. Write its dimensions as $p,s$.
It occupies the right edge and $p\le a$, $s\le b$ with at least one
strict inequality. If it touches the top, compare with the preceding
disjoint calculation for dimensions $a,b$. Each removed row or column
saves at least five gross units and costs at most one in transfer.
If only $z$ touches the top, its two coordinate distances from $P$
are one, so $P$ begins at column $k+1$ and at row at least $l+2$.
Then $p=a$, $s\le b-2$. The additional loss is at most $b-s$ on
the right and $a$ on top. The net saving is at least
$(b-s)(a+2)-a\ge6$. In either case $D\ge3+4-7.5$, which suffices
with two reserves.

We are left with a peel and a shared column, or with an unpeelable
$T$. We treat these in the next two sections.
\reflean{\code{PeelCost}, \code{Diagonal}, \code{Small}, \code{DiagPlus},
\code{Reduction}, \code{Symmetry}, \code{Normal}.}

\section{A connector above a shared column}\label{connector}
Let $P$ share a column with $S$. Since $P$ is at distance at least
three from $S$, its bottom is at least $l+3$. Thus $z$ supplies the
bottom of $T$. Write
\[
 P=[f+1,m-j]\times[l+u+1,n],\quad
 p=m-f-j,\quad s=n-l-u .
\]
Indeed $z$ lies at height $l+e$ with $u-1\le e\le2$, so it lies
strictly to the right of $S$ by separation. Hence $P$ supplies the
left edge, and $z$ supplies the right edge if $j>0$. The distance
$u+1-e+j$ is at most two, giving
\begin{equation}\label{options}
 (j,u)\in\{(0,2),(1,2),(0,3)\}.
\end{equation}
If $f=1$, \eqref{rank} gives $a=1$ and $l\ge s+u-1$, since
$g=l+e-1$. If $l=2$, the witness $T$ above $S$ gives $k-f\le5$.

\paragraph{Four transfers.}
Let $B,H,L,R'$ be the parent charge minus the corresponding
child charge on the bottom, top, left and right, respectively. Use
$S$ on the bottom and left and $P$ on the top and right, even when
$j=1$ on the right, where only the parent cap is used. Put $d=f+j$.
Then
\begin{align*}
 B&\le\min(a,(m-7)_+), &H&\le\min(d,(m-7)_+),\\
 L&\le\min(s+u,(n-7)_+), &R'&\le\min(l+u+js,(n-7)_+).
\end{align*}
If $s=2$ and $d\le2$ then $H\le0$, since the parent witness covers
at most five columns of $P$ and at most seven overall. Also $T$
gives a charge at least $(k-3f/2-7)_+$ on the top of $S$.

Write $C_S=U(S)-\wt|A_S|$. For $C_P$ subtract from $W(p,s)$ just
the top and right charges and $\wt |A_P|$. Both quantities dominate
the respective reserves by minimality of the failure. Retain the
improvements $C_S\ge12$ at $(k,l)=(4,3)$ and $C_P\ge10$ at
$(p,s)=(5,2)$ from Lemma~\ref{thinlem}.

If $a=1$, then $z=(m,l+2)$. When also $u=2,j=0,s=2,p\ge6$,
the last column of $P$ contains just one seed. A second would make
the lower seed redundant in the presence of $z$. The penultimate
column is empty. A seed there and the last seed could merge and
take in $z$, forming a proper subnode of $T$ within distance two
of $S$. The two-row starting pair is therefore in the first $p-2$
columns. Growth fills that prefix since there is no double empty
column and its last column is occupied. The two-row count gives
$3|A_P|\le 2p+3$, hence $C_P\ge7.5$.

\paragraph{When an outside witness helps.}
Still assume $a=1$. If a parent left witness covers rows $l,l+1$,
it can merge with $S$ and then take in $z$. If a right witness covers
$l+1,l+2$, it merges first with $z$ and then with $S$. Either event
produces a rectangle covering the full parent width up to at least
row $l+2$, using no seed of $P$. Applying vertical growth to its
union with $P$ yields
\[
 3|A_P|\le 2s+u-1.
\]
For $u=2$ the extra height is at most $s$. For $u=3$ it is at most
$s+1$, and in case of equality the first gap is two. Only the top
and right charges of $P$ are needed, together at most $p+s$. Thus
for $p\ge3$ we may use
\[
 C_P\ge (p+3)(s+3)-p-s-\tfrac52(2s+u-1)
       \ge 4p+\half-\tfrac52(u-2).
\]
In the absence of either event a left witness confined below the cut
transfers without loss, and otherwise covers at most $s+u$ rows.
A right witness covers at most $\max(l+1,s+u-1)$ rows. Hence
\[
 L\le(s+u-7)_+,\qquad R'\le\pos{\max(l+1,s+u-1)-7}.
\]

\paragraph{Scalar check.}
Set $X=(7+3f/2-k)_+$, $Y=a+d-B-H$. After adding the new top
charge on $S$, the available surplus above the required parent
reserve is at least
\begin{align}
 &al+(f+j)s+(u-2)m+a+\half f+2j+3u-\tfrac{47}{2}\notag\\
 &\hspace{25mm}{}+X+Y+C_S+C_P-C(m,n)-L-R'.\label{scalar}
\end{align}
The positive top charge of $S$ in $D$ offsets the deduction in $C_S$.
The gross difference before charging the connector is
$al+ds+um+3(a+d+u-m)-9$. Subtract $7.5$ and use
$(k-3f/2-7)_+=k-3f/2-7+X$ to get \eqref{scalar}.

We include the exact arithmetic verification as a short Lean component
(\code{Bill.lean}). To specify the check, take $m\ge5$, $l,s,p\ge2$,
$a,f\ge1$, $k=m-a>f$, and all the conditions above.
Let $A=\min(a,2)$ and $F_0=\min(f,2)$. In \eqref{scalar} replace
$al$ by $Al+2(a-A)$ and $fs$ by $F_0s+2(f-F_0)$, both lower bounds.
Split into the three pairs $(A,F_0)=(1,1),(1,2),(2,2)$ and the three
choices in \eqref{options}. Each resulting implication is linear over
integers after doubling. In particular, use independent integer
variables for twice each of $X,Y,L,R',C_S,C_P,C(m,n)$. Retain only
their bounds from the structure \code{Bill}, without substituting
the area formulas for the surpluses. The less immediate bounds are
as follows.
\begin{itemize}
\item $Y\ge0$, with $Y\ge a+d$ for $m\le7$,
$Y\ge d-(m-7)$ for $m\ge7$, and $Y\ge d$ for $s=2,d\le2$.
\item $C_S\ge8$ for $k\ge5$ and $3\le l\le6$, or $k=4,l\ge3$.
In the latter case $l=3$ uses the sharper bound above.
Also $C_P\ge8$ for $p\ge5$ and $3\le s\le4$.
\item For $a=1$, take the disjunction of the extra bound for
$C_P$ when $p\ge3$ and the two improved side bounds.
\end{itemize}
The nine implications are proved by \code{grind} with ring reasoning
disabled. The theorem \code{Bill.cost} restores the two nonnegative
products and gives nonnegativity of \eqref{scalar}. This contradicts
failure of \eqref{budget}.
\reflean{\code{Bridge}, \code{Cross}, \code{Trim}, \code{BridgePay},
\code{Bill}, \code{Account} and \code{Bridge.impossible} in \code{Upper}.
The integer check is part of the proof. It has no external solver input.}

\section{The second split}\label{triple}
Suppose $T$ cannot be peeled. Use Lemma~\ref{selection} in $T$,
restricting the first child $P$ to meet the left side. Let the
other child be $Q$. Both are proper subnodes of $T$. Since $P$
shares a column with $S$, it begins at least three rows above $S$
and cannot touch the bottom of $T$. The opposite corners are forced.
Use the coordinates
\[
\begin{array}{c|cc|cc}
 &\text{columns}&\text{rows}&\text{width}&\text{height}\\ \hline
 S &[1,k]&[1,l]&k&l\\
 P &[f+1,m-\delta]&[l+u+1,n]&p=m-f-\delta&s=b-u\\
 Q &[k+v+1,m]&[g+1,n-\epsilon]&t=a-v&q=n-g-\epsilon .
\end{array}
\]
All six child dimensions are at least two. Also $u\ge2$,
$\delta,\epsilon\ge1$. Write $X=k-f\ge1$ and $H=l-g\ge-1$.
If $H>0$, then $v\ge2$ by separation from $S$. If $H=-\eta\le0$,
then $v\ge1-\eta$. A top seed of $Q$ is a proper subnode, at
distance at least three from $P$. Its distance is at most
$\delta+(1+\epsilon-s)_+\le\delta+\epsilon-1$, so
$\delta+\epsilon\ge4$.

\paragraph{Common calculation.}
Define
\begin{align*}
 B_0&=(f+\delta)b+a(g+\epsilon)-ab-2a-2b-\tfrac32(f+g),\\
 J(w)&=\pos{\min(7,n)-w},\qquad I(f,X)=\pos{7+f/2-X}.
\end{align*}
Here $D=U(R)-U(S)-U(P)-U(Q)$. Transmit the bottom and left sides
to $S$, the top to $P$ and the right to $Q$. The respective losses
are at most $a,b-J(l),f+\delta,g+\epsilon-J(q)$. On $S$, the
sibling $T$ also gives top and right charges at least
$(X-7-f/2)_+$ and $(H-7-g/2)_+$. The gross difference equals
\[
 (f+\delta-a)b+a(g+\epsilon)+(u-3)p+(v-3)q+3(u+v)-18 .
\]
Using $X=p+\delta-a$, $H=q+\epsilon-b$ yields
\begin{align}
 D+10\ \ge\ &B_0-10+(u-2)(p+3)+(v-2)(q+3)\notag\\
             &+I(f,X)+I(g,H)+J(l)+J(q).\label{triplecost}
\end{align}
If $r=\min(a,b)\ge3$, then
\begin{equation}\label{base}
 B_0\ge r(r-3)+(r-5/2)(f+g-2r).
\end{equation}
For this scalar calculation exchange the axes if necessary to have
$a=r$. Expand $B_0$ as
\[
 r(r-3)+(r-3/2)(f+g-2r)+r(\delta+\epsilon-4)
 +(f+\delta-r-2)(b-r).
\]
If the last term is negative then $f=r,\delta=1$ and $g\ge b$ by
\eqref{rank}. This proves \eqref{base}, and the coefficient can be
increased to $r-3/2$ when $f,g>r$.

\subsection{Overlapping on one axis}
Here $g=l+\eta$ for $\eta\in\{0,1\}$, $a\ge2$, $b\ge4$.
Put $h=u-\eta$, so that $q=b-\eta-\epsilon$ and the signed vertical
overlap of $P,Q$ is $q-h$. If $q>h$, the top seed forces
$\delta\ge3$. If $\delta=1$, separation of that seed forces $q\le h-1$.
If $h=1$, a leftmost seed of $Q$ has vertical distance at most one
from $P$, so $\delta\ge t+1$.

When $t=2$ we have $q-h\le2$. Otherwise mergeability forces
$\delta=3$, and no seed in the left column of $Q$ may lie in the
overlap. Let $y$ be the bottom row of $P$. The two-column starting
pair has rows at most $y$, since its left seed is below $y$. From
the pair, grow within $Q$ toward its top. If the current top is
below $y$, another occupied row occurs within two steps, strictly
below the top of $Q$. We thus reach $y$ with a proper subnode at
distance at most two from $P$, contradicting the second selection.

Let $z=\min(7,n)$ and put $E_Q=5$ for $(t,q)=(2,2)$, $E_Q=5/2$
for $(2,3)$ and zero otherwise. This is available in addition to
the three reserves of five. If $m\le6$, $X\le2$ and $I(f,X)$
pays the possible additional parent reserve of three. Since $n\ge6$,
\eqref{triplecost} reduces the task to
\begin{align}
 3(7-z)\le\ & B_0+g/2+J(l)-3+\eta+5(u-2)\notag\\
 &+(v-2)(q+3)+J(q)+E_Q . \label{oneaxis}
\end{align}

Here are details of the arithmetic check of \eqref{oneaxis}.
For $a\ge3$, \eqref{base} gives $B_0\ge0$. When $v\ge2$,
$g\ge4$ and $z=7$, so $g/2+J(l)\ge(7+\eta)/2$ suffices.
If $v=0,1$ and $q\le h$, then $z=7$. The sum
$5(u-2)+(v-2)(q+3)+J(q)$ is at least $3q+5\eta-6$ for $v=1$
and at least $2q-4$ for $v=0$, when $\eta=1$.

For $v=0,1$ and $q>h$, use
\begin{equation}\label{boost}
 B_0+g/2+J(l)\ge2b-15/2+4(\delta-3)+z+\eta .
\end{equation}
Indeed $B_0-g/2\ge2b-15/2+(\delta-3)b$. To verify it put
$\epsilon=1$ and cancel the $\delta$ terms. The expression increases
in $f,g$ with slopes $b-3/2,a-2$. For $a\le b$ substitute
$(f,g)=(a,b)$ or $(a+1,a)$ according as $f=a$ or $f>a$.
For $a>b$ use $(a,b)$ or $(b,b+1)$ according as $g=b$ or $g>b$.
The resulting differences are nonnegative for $a\ge3,b\ge4$.
Now $g+J(l)\ge z+\eta$ gives \eqref{boost}.
For $z=7$ substitute $q\le b-1-\eta$ and $J(q)\ge7-q$ when
$v=1$. When $v=0$, $\eta=1$ and
$4(\delta-3)+5(u-2)\ge4$, since $u=2$ forces $\delta\ge4$.
For $z=6$ we have $l=2,b=4,\eta=1,q=2$ and $J(q)=4$.
These bounds give \eqref{oneaxis}.

Finally $a=2$ forces $v=0,\eta=1,t=2$. Direct substitution gives
\[
 B_0+g/2+J(l)\ge(\delta-2)b+2\epsilon+z-6+\tfrac52(f-2).
\]
For $q\le u-1$ the tail expression $5(u-2)-2(q+3)+J(q)$ is at
least $z-7$. Here $2\le s=q+1+\epsilon-u\le\epsilon$, so when
$\delta\ge2$ the term $(\delta-2)b+2\epsilon$ is at least four.
When $\delta=1$, $q\le u-2$ improves the tail bound by five and
$B_0+g/2\ge-1$ follows from \eqref{rank}, splitting at $f=2$.
For $q>u-1$ use $\delta\ge3$, $b=q+1+\epsilon$ and $q\le u+1$.
The right side of \eqref{oneaxis} before $E_Q$ is at least
$3\epsilon+2z-13-2q+5(u-2)\ge2z-22+3u$.
At $z=7$ only $u=2$ can need $E_Q$, and then $q=2,3$.
At $z=6$ we have $q=2$ and the first lower bound is at least $-2$.
This proves \eqref{oneaxis}.
\reflean{\code{Triple}, \code{Base3}, \code{SingleCost}, \code{Margin}
and \code{Single}. In particular \code{Triple.both} rules out this case.}

\subsection{Overlapping on both axes}
Here $a,b\ge4$ and $m,n\ge9$. Write
$c_S=U(S)-\wt|A_S|-5\ge0$. Failure of the bound implies by
\eqref{triplecost}
\[
 B_0+I(f,X)+I(g,H)+c_S<10 .
\]
From \eqref{base}, $r=4$. With $h=f+g-8$ this gives
\[
 0\le h\le3,\quad X,H\ge4,\quad X+H\ge13+2h,\quad c_S<6 .
\]
If both $f,g\ge5$, the stronger coefficient gives $f=g=5$,
$X,H\ge9$, hence $k,l\ge14$.

Any proper subnode of $S$ within distance two of $T$ must start
at column and row at least five. Otherwise merging it with $T$ would
give a node of minimum deficit less than four, contradicting the
first selection. The merge cannot fill the parent, by \eqref{trace}.
As $X,H\ge4$, peeling $S$ would leave a rectangle still meeting $T$
and losing at most two in either dimension. Thus $S$ cannot be peeled.
Split $S$ once more by Lemma~\ref{selection}. Since $k,l\ge8$, the
side caps alone give
\[
             U(S)\ge kl+k+l+37 .
\]

If the two children occupy the upper left and lower right, neither
can approach $T$. The former has width at most $f-2$ and the latter
height at most $g-2$. Charging both at gross cost gives
\[
 U(S)-\wt |A_S|\ge kl+k+l+37-(f+1)(l+3)-(g+1)(k+3)\ge11.
\]
Indeed the middle expression equals $XH+31-fg-3(f+g)$.
Use $XH\ge4(X+H-4)$ and $fg\le16+4h+1$, since $f,g$ can
both exceed four only when both are five.

Otherwise the upper-right child meets $T$ and starts at coordinates
at least five. Its rightmost and highest seeds lie outside $T$
by \eqref{trace}, so $f,g\ge5$. Now $f=g=5$, and its seeds all
lie in column five or row five. There are at most $k+l-9$ such
positions. The lower-left child cannot approach $T$, so one
dimension is at most three or both are at most five. Its gross
cost is at most $6(\max(k,l)+3)$. Thus
\[
 U(S)-\wt |A_S|\ge kl+k+l+37-6(\max(k,l)+3)-\wt(k+l-9)\ge11
\]
using $k,l\ge14$. Both orientations contradict $c_S<6$.
This finishes Proposition~\ref{ind} and the upper bound.
\reflean{\code{DoubleCost}, \code{Secondary}, \code{Double} and
\code{Upper}. The final exclusion uses \code{Triple.impossible}
and \code{Bridge.impossible}.}

\section{A lower bound at every square size}
A \emph{corner-avoiding} block fills its rectangle and, after deletion
of any seed, leaves both the top-left and bottom-right $2$ by $2$
corners entirely uninfected. We use the seven-column block of
Fern\'andez Burl\'o \cite[Lemma 4]{FB}. For $j\ge0$ it has height
$3j+8$ and $4j+12$ seeds. The original Lean proof supplies both
the count and the deletion condition.

For clarity, take two corner-avoiding blocks with widths $w_1,w_2$
and heights $h_1\le h_2$, all dimensions at least three. Apply the
join of Morris \cite[Lemma 4]{M}. Leave the first block in place,
translate the second by $(w_1+3,2)$ and add
\[
              (w_1+1,1),\qquad (w_1+3,h_2+2).
\]
Each block absorbs its adjacent site. The expanded rectangles are
at distance two, so the new dimensions are $w_1+w_2+3$ and $h_2+2$.
Deleting an added site leaves the two parts at distance three.
If an old seed is deleted, the damaged block cannot reach its adjacent
site because of the empty corner. Its closure stays at least three
from the opposite expanded block, which is also separated from the
unused adjacent site. In every case the two new designated corners
remain empty. This verifies the join for unequal sizes.

In the doubling construction of \cite[Lemma 6]{M} and
\cite[proof of Theorem 1]{FB}, the leaf count is a power of two.
We allow any $1\le r\le2^d$ and join $r$ equal leaves in a binary tree, splitting
the number of leaves as evenly as possible and putting the taller child
on the right. At each join the maximum child height increases by two,
and the seed count plus two is additive. We obtain a block of width
$10r-3$, height at most $3j+8+2d$, and size $r(4j+14)-2$.

Any such block fitting in the square can be extended without losing
its old seeds. Place it at the lower left and add every remaining site
on the bottom row and left column. These sites fill the new columns
and rows against the old rectangle. After deleting an old seed the two
added segments are at distance at least three from the damaged closure
by corner avoidance, and also from each other. Thus every old seed is
still essential. Minimize the extended set by inclusion.

Write $d=\lfloor\log_2 n\rfloor$. For $2n\le4d+21$ the lower bound is immediate. Otherwise $n\ge10$.
Take
\[
 r=\lfloor n/10\rfloor,\quad
 j=\lfloor(n-8-2d)/3\rfloor .
\]
Then $1\le r\le2^d$, $j\ge0$ and the tree fits. Since $n\le10r+9$
and $4n\le3(4j+14)+8d$,
\[
 2n^2\le20rn+18n\le15r(4j+14)+40rd+18n
 \le15E(n)+(4d+21)n .
\]
The last step uses $30\le3n$ and $10r\le n$. This proves \eqref{low}.
Divide \eqref{up} on squares and \eqref{low} by $15n^2$.
Both error terms tend to zero, proving Theorem~\ref{main}.
\reflean{\code{MinPerc.Gen.blk\_good}, \code{MinPerc.Gen.card\_blk},
\code{Morris.joinGood}, \code{Morris.tree}, \code{Morris.extendGood},
\code{Morris.finite\_lower}, \code{Morris.density\_of\_bounds}.}

\section{Formal verification and provenance}\label{formal}
The accompanying source is a proof in Lean 4.36.0 with mathlib
v4.36.0. The file \code{MinPerc/Basic.lean} defines cells as pairs of
integers, the four neighbours, inductive infection, percolation and
minimality under strict inclusion. The natural number \code{MinPerc.E n}
is the supremum of the possible seed counts in the square. The
rectangular theorem quantifies over every minimal percolating set,
so no choice of optimizer is required. The last theorem in
\code{Morris.lean} has the following type, with \code{E} from
\code{MinPerc}. Here the limit is in the real numbers.
\[
 \operatorname{Tendsto}\left(n\in\NN\longmapsto
          \frac{E(n)}{n^2}\right)\ \mathrm{atTop}\ \bigl(\mathcal N(2/15)\bigr).
\]
Every part of Theorem~\ref{main} is formalized. The proof files are
also the precise specification of the finite arithmetic case checks.
The companion \code{Audit.lean} prints the dependencies of the principal
theorems. The limit uses only \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. No unproved declarations, external solver
certificates or native evaluation are required. A clean build of the
project used an existing compiled mathlib distribution. This checks
the formal statements. The mathematical interpretation and the
exposition remain open to independent review.

The original \code{MinPerc} library, including the width-seven proof,
comes from the MIT-licensed ancillary files of \cite{FB}.
The unequal join adapts that library's code. The proof here supplies
a separate upper bound and derives the lower estimate on the full
sequence. The convergence assumption in the earlier conditional
lower-bound theorem is not used.

\paragraph{Contribution statement.}
Su XU selected the question, directed the investigation, requested
attempts to disprove the proposed value and required formal verification.
Su XU contributed no mathematical argument and has not independently
verified the proof.
OpenAI ChatGPT in Codex developed the new arguments, wrote and ran
the exploratory and verification code, constructed the new Lean proofs
and drafted this text.

\smallskip
\noindent{\footnotesize\color{ink}Text released under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The code has separate licence notices.}
\end{document}